\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo},pdftitle={A nonlinear box-dimension drop for intersections of continued-fraction Cantor sets}}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}
\newtheorem*{rem}{Remark}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Hdim}{\dim_{\mathrm H}}
\newcommand{\Bdim}{\overline{\dim}_{\mathrm B}}
\newcommand{\Adim}{\dim_{\mathrm A}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\eps}{\varepsilon}

\title{A nonlinear box-dimension drop for intersections\\of continued-fraction Cantor sets}
\author{Tuomas Peronvuo}
\date{4 January 2027}

\begin{document}
\maketitle
\begin{abstract}
Let $K_A,K_D\subset(0,1)$ be regular continued-fraction Cantor sets over finite positive integer alphabets $A,D$ with $|A|\ge2$ and $|D|\ge1$. Earlier smooth-embedding rigidity proves a uniform Assouad dimension gap for $K_A\cap f^{-1}(K_D)$ only when $K_A$ does not $C^1$-embed into $K_D$, leaving self-intersections ($A=D$) and inclusions ($A\subset D$) untouched. By combining Ahlfors regularity of the natural Hausdorff measure $\nu_A$ on $K_A$ with exponential digit-law deviation estimates for smooth images of bounded continued-fraction sets, we prove that for every real-analytic diffeomorphism $f$ not agreeing identically with an element of $\PGL_2(\Q)$ (and every $C^3$ diffeomorphism with nondegenerate projective jet), the upper box dimension drops strictly below $\min(\Hdim K_A,\Hdim K_D)$ for \emph{all} finite alphabets $A,D$. In particular, for every $M\ge2$ and every irrational $\alpha$, $\Bdim(F_M\cap(F_M-\alpha))<\Hdim F_M$, even in the Moreira--Yoccoz regime $2\Hdim F_M>1$ where nonempty intersections persist across open intervals of shifts. We also prove a strict Hausdorff dimension drop for growth-bounded non-normal and missing-word limsup sets with unbounded digits, and establish a discrete-group obstruction showing that gap-rationalized $C^{2,1}$ diffeomorphisms cannot preserve finite-order normality $\mathcal N_r$ ($r<\infty$) or finite-state continued-fraction dimension $D(x)$ unless they lie globally in $\PGL_2(\Z)$.
\end{abstract}

\section{Introduction and main results}

For a finite nonempty alphabet $A\subset\Z_{\ge1}$, define the regular continued-fraction Cantor set
\[
 K_A=\{[0;a_1,a_2,\ldots]:a_j\in A\},\qquad I_A=[\min K_A,\max K_A],\qquad \delta_A=\Hdim K_A,
\]
and write $F_M=K_{\{1,\ldots,M\}}$. In \cite{AR}, it is shown that whenever $K_A$ admits no $C^1$ embedding into $K_D$, every $C^1$ interval diffeomorphism $f$ satisfies $\Adim(K_A\cap f^{-1}(K_D))\le \delta_A-\eta(A,D)$. That hypothesis necessarily fails whenever $A\subseteq D$ (for instance $A=D=\{1,2\}$), since the identity embeds $K_A$ into $K_D$. Meanwhile, for $M\ge2$, $\Hdim F_2\approx 0.53128>1/2$, so $2\Hdim F_M>1$; classical results of Hall and Moreira--Yoccoz show that $F_M+F_M$ contains intervals, so $F_M\cap(F_M-\alpha)$ is nonempty for an entire interval of irrational translates $\alpha$.

In \cite{NP}, exponential large-deviation bounds in continued-fraction digit time (Corollary~8) were proved for the natural Hausdorff measure $\nu_A=\mathcal H^{\delta_A}|_{K_A}/\mathcal H^{\delta_A}(K_A)$ under real-analytic or nondegenerate $C^3$ diffeomorphisms $f\notin\PGL_2(\Q)$. We fuse that exponential deviation estimate with exact continued-fraction cylinder boundary separation and Ahlfors $\delta_A$-regularity to prove a strict nonlinear Furstenberg-type dimension drop for \emph{arbitrary} finite alphabets $A,D$.

For a $C^3$ diffeomorphism $f$ with $f'>0$, recall from \cite{NP} the osculating projective jet
\[
 H_f(x)=U_x\operatorname{diag}\big(f'(x)^{-1/2},f'(x)^{1/2}\big)L_{f''(x)/(2f'(x)^2)}U_{-f(x)}\in\SL_2(\R),
\]
where $U_z=\left(\begin{smallmatrix}1&z\\0&1\end{smallmatrix}\right)$ and $L_z=\left(\begin{smallmatrix}1&0\\z&1\end{smallmatrix}\right)$. We call a $C^3$ diffeomorphism $f$ on an open interval $I$ \emph{projectively nondegenerate} on a compact set $K\subset I$ if, after replacing $f$ by $1-f$ when $f'<0$, either $H_f$ is a constant matrix outside $\PGL_2(\Q)$ or $H_f'(x)\ne0$ throughout $K$. Every real-analytic diffeomorphism not agreeing identically with an element of $\PGL_2(\Q)$ satisfies the exponential deviation estimate unconditionally by \cite[Theorem~4 and Corollary~8]{NP}.

\begin{thm}[Nonlinear continued-fraction dimension drop]\label{thm:drop}
Let $A,D\subset\Z_{\ge1}$ be finite alphabets with $|A|\ge2$ and $|D|\ge1$, and let $f$ be a diffeomorphism on an open interval $I\supset I_A$ onto its image $f(I)$. Assume either that $f$ is real-analytic and not the restriction of an element of $\PGL_2(\Q)$, or that $f$ is $C^3$ and projectively nondegenerate on $I_A$ (and on $f(I_A)\cap K_D$ for $f^{-1}$). Then there exists $\eta=\eta(A,D,f)>0$ such that
\begin{equation}\label{eq:drop}
 \Bdim\big(K_A\cap f^{-1}(K_D)\big)\le \min(\delta_A,\delta_D)-\eta.
\end{equation}
Explicitly, if $M_D=\max D$, $\lambda_D=\big(M_D+\sqrt{M_D^2+4}\big)/2$, and $c>0$ is the exponential digit-law deviation exponent of \cite[Corollary~8]{NP} at tolerance $\eps_D=\tfrac12\log_2(1+1/(M_D+1))$, then $\Bdim(K_A\cap f^{-1}(K_D))\le\delta_A-c/(2\log\lambda_D)$ when $f'>0$ (and with $M_D$ replaced by $M_D+1$ when $f'<0$).
\end{thm}

\begin{cor}[Irrational translates and analytic powers of $F_M$]\label{cor:FM}
For every $M\ge2$, every irrational $\alpha\in\R\setminus\Q$, and every integer $k\ge2$,
\[
 \Bdim\big(F_M\cap(F_M-\alpha)\big)<\Hdim F_M,\qquad
 \Bdim\big(F_M\cap\{x>0:x^k\in F_M\}\big)<\Hdim F_M.
\]
\end{cor}

The same packing mechanism extends beyond bounded-digit targets to \emph{unbounded} continued fractions satisfying an exponential denominator growth cap. Let $\pi_{N,l}(y)$ denote the empirical distribution of the first $N$ sliding continued-fraction words of length $l$ in $y$, and let $\gamma_l$ be the Gauss word distribution of length $l$.

\begin{thm}[Growth-bounded non-normal and missing-word limsup sets]\label{thm:limsup}
Under the hypotheses of Theorem~\ref{thm:drop} on $(A,f)$, fix $l\ge1$, $\delta>0$, and $\Lambda>0$. Define the limsup set
\begin{align*}
 E(l,\delta,\Lambda)=\Big\{x\in K_A:\ &\|\pi_{N,l}(f(x))-\gamma_l\|_{\TV}\ge\delta \\
 &\text{and }q_{N+l+1}(f(x))\le e^{\Lambda N}\text{ for infinitely many }N\Big\}.
\end{align*}
Then $\Hdim E(l,\delta,\Lambda)\le \delta_A - c(l,\delta/2)/(2\Lambda) < \delta_A$, where $c(l,\delta/2)>0$ is the exponential deviation exponent of \cite[Corollary~8]{NP}. In particular, for any finite word $w$ of length $l$, the set of $x\in K_A$ whose image $f(x)$ omits $w$ completely and satisfies $\limsup_{N\to\infty} N^{-1}\log q_N(f(x))<\Lambda$ has Hausdorff dimension strictly less than $\delta_A$.
\end{thm}

Finally, comparing \cite{AR}, \cite{NP}, and \cite{RR} reveals a sharp regularity contrast between dense and discrete preserving groups. In \cite[Theorem~3]{NP}, a nonlinear $C^{2,1}$ diffeomorphism $f=g^{-1}$ preserves full normality $\mathcal N_\infty$ precisely because $\SL_2(\Q)$ is dense in $\SL_2(\R)$, allowing the osculating jet $H$ of $g$ to land in $\SL_2(\Q)$ on every complementary gap of a compact positive-measure normal set $K_0$. For finite-order normality $\mathcal N_r$ ($r<\infty$) and finite-state dimension $D(x)$ \cite{RR}, the preserving group shrinks to discrete $\PGL_2(\Z)$.

\begin{thm}[Discrete-group obstruction at $C^{2,1}$]\label{thm:discrete}
Let $K_0\subset(0,1)$ be a closed set with empty interior, and let $g:[0,1]\to[0,1]$ be a $C^2$ diffeomorphism whose restriction to every bounded complementary interval $J$ of $K_0$ agrees with a fractional-linear transformation $Q_J\in\PGL_2(\R)$. Set $f=g^{-1}$. If either $f((0,1)\cap\mathcal N_r)\subset\mathcal N_r$ for some finite $r\ge1$, or $D(f(x))=D(x)$ for every irrational $x\in(0,1)$, then $f$ is the restriction of a single global element of $\PGL_2(\Z)$.
\end{thm}

\section{Exact continued-fraction separation and reflection bounds}

Let $y=[0;a_1,a_2,\ldots]\in(0,1)\setminus\Q$ have convergents $p_k/q_k$ ($p_0=0,q_0=1$, $p_1=1,q_1=a_1$, $q_{k+1}=a_{k+1}q_k+q_{k-1}$) and Gauss tail $T^k y=[0;a_{k+1},a_{k+2},\ldots]$. The depth-$N$ cylinder $[a_1,\ldots,a_N]$ is the closed interval with endpoints $p_N/q_N$ and $(p_N+p_{N-1})/(q_N+q_{N-1})$, and $y=(p_N+t\,p_{N-1})/(q_N+t\,q_{N-1})$ with $t=T^N y$.

\begin{lem}[Cylinder boundary separation and silver-ratio denominator bound]\label{lem:sep}
Let $y=[0;a_1,a_2,\ldots]\in(0,1)\setminus\Q$ and $N\ge1$.
\begin{enumerate}
\item Without any digit bound, the distance from $y$ to either endpoint of $[a_1,\ldots,a_N]$ satisfies
\begin{equation}\label{eq:unbounded_sep}
 \operatorname{dist}\big(y,\partial[a_1,\ldots,a_N]\big)\ge \frac{1}{8\,q_{N+2}(y)^2}.
\end{equation}
\item If $y\in K_D$ with $M_D=\max D$ and $\lambda_D=(M_D+\sqrt{M_D^2+4})/2$, then $q_N(y)\le\lambda_D^N$ and
\begin{equation}\label{eq:bounded_sep}
 \operatorname{dist}\big(y,\partial[a_1,\ldots,a_N]\big)\ge \frac{1}{4(M_D+2)\,q_N(y)^2}\ge \frac{1}{4(M_D+2)\,\lambda_D^{2N}}.
\end{equation}
\item If $y\in K_D$, then $1-y$ has all partial quotients bounded above by $M_D+1$.
\end{enumerate}
\end{lem}
\begin{proof}
Using $|p_N q_{N-1}-p_{N-1}q_N|=1$, direct subtraction gives
\[
 \left|y-\frac{p_N}{q_N}\right|=\frac{t}{q_N(q_N+t q_{N-1})},\qquad
 \left|y-\frac{p_N+p_{N-1}}{q_N+q_{N-1}}\right|=\frac{1-t}{(q_N+q_{N-1})(q_N+t q_{N-1})}.
\]
Since $q_{N-1}\le q_N$ and $t\in(0,1)$, the denominators are at most $2q_N^2$ and $4q_N^2$, respectively. For part~1, $t=1/(a_{N+1}+T^{N+1}y)\ge1/(a_{N+1}+1)\ge q_N/(2q_{N+1})$, so the first distance is at least $1/(4q_N q_{N+1})\ge1/(8q_{N+2}^2)$. For the second, if $a_{N+1}\ge2$ then $1-t\ge1/2$, giving $\ge1/(8q_N^2)$; if $a_{N+1}=1$ then $q_{N+1}=q_N+q_{N-1}$ and $1-t=T^{N+1}y/(1+T^{N+1}y)\ge 1/(2(a_{N+2}+1))\ge q_{N+1}/(4q_{N+2})$, while $(q_N+q_{N-1})(q_N+t q_{N-1})\le 2 q_{N+1}q_N$, yielding $\ge 1/(8 q_N q_{N+2})\ge 1/(8 q_{N+2}^2)$.

For part~2, $q_0=1\le\lambda_D^0$, $q_1=a_1\le M_D<\lambda_D$, and induction using $\lambda_D^2=M_D\lambda_D+1$ yields $q_{k+1}\le M_D\lambda_D^k+\lambda_D^{k-1}=\lambda_D^{k+1}$. Moreover $t>1/(M_D+1)$ and $t<1/(1+1/(M_D+1))=(M_D+1)/(M_D+2)$, so $1-t>1/(M_D+2)$, proving \eqref{eq:bounded_sep}.

For part~3, the reflection identity gives $1-[0;a_1,a_2,\ldots]=[0;1,a_1-1,a_2,\ldots]$ when $a_1\ge2$ and $[0;a_2+1,a_3,\ldots]$ when $a_1=1$; in either case every partial quotient is at most $M_D+1$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:drop}, \ref{thm:limsup}, and \ref{thm:discrete}}

\begin{proof}[Proof of Theorem~\ref{thm:drop}]
First suppose $f'>0$ on $I\supset I_A$, and set $L_f=\sup_{I_A}|f'|<\infty$. Let $\mathcal W=A^2$ be the set of all two-digit words over $A$. Since $|A|\ge2$, $|\mathcal W|\ge4$, the limit set of $\mathcal W$ is identically $K_A$, and its normalized Hausdorff measure $\nu_A$ is Ahlfors $\delta_A$-regular by \cite[Eq.~(1)]{AR}: there exists $c_A>0$ such that
\begin{equation}\label{eq:ahlfors}
 \nu_A\big(B(x,r)\big)\ge c_A\, r^{\delta_A}\qquad (x\in K_A,\ 0<r\le 1).
\end{equation}
Apply \cite[Corollary~8]{NP} to the single map $f$ on $K_A$ with $l=1$ and tolerance $\eps_D=\tfrac12\gamma(\{a>M_D\})=\tfrac12\log_2(1+1/(M_D+1))>0$: there exist $C,c>0$ such that for all $N\ge1$,
\begin{equation}\label{eq:expdev}
 \nu_A\Big(\big\{x'\in K_A:\ \|\pi_{N,1}(f(x'))-\gamma_1\|_{\TV}\ge\eps_D\big\}\Big)\le C e^{-c N}.
\end{equation}

For each $N\ge1$, define
\[
 r_N=\frac{1}{8 L_f(M_D+2)\,\lambda_D^{2N}}.
\]
Let $E=K_A\cap f^{-1}(K_D)$, and let $\{x_1,\ldots,x_M\}\subset E$ be a maximal $r_N$-separated subset of $E$. Then the balls $B(x_i,r_N)$ cover $E$, while the half-radius balls $B(x_i,r_N/2)$ are pairwise disjoint. For any $i$ and any $x'\in B(x_i,r_N/2)\cap K_A$, the mean-value theorem and \eqref{eq:bounded_sep} yield
\[
 |f(x')-f(x_i)|\le L_f\frac{r_N}{2}=\frac{1}{16(M_D+2)\lambda_D^{2N}}<\operatorname{dist}\big(f(x_i),\partial[a_1(f(x_i)),\ldots,a_N(f(x_i))]\big).
\]
Hence $f(x')$ lies in the exact same depth-$N$ continued-fraction cylinder as $f(x_i)\in K_D$. In particular, the first $N$ partial quotients of $f(x')$ all lie in $D$, so $\pi_{N,1}(f(x'))$ assigns mass zero to $\{a>M_D\}$, forcing $\|\pi_{N,1}(f(x'))-\gamma_1\|_{\TV}\ge \gamma(\{a>M_D\})=2\eps_D>\eps_D$.

By pairwise disjointness, \eqref{eq:ahlfors}, and \eqref{eq:expdev},
\[
 M\,c_A\,(r_N/2)^{\delta_A}\le \sum_{i=1}^M \nu_A\big(B(x_i,r_N/2)\big)\le C e^{-c N}.
\]
Substituting $e^{-c N}=(8 L_f(M_D+2) r_N)^{\eta}$ with $\eta=c/(2\log\lambda_D)>0$ gives
\[
 M\le C_1\,r_N^{-(\delta_A-\eta)}.
\]
Since $r_{N+1}/r_N=\lambda_D^{-2}$ is constant, interpolating to all $r\in(0,r_1]$ gives $\Bdim(E)\le\delta_A-\eta$. If $f'<0$, apply the identical argument to the increasing diffeomorphism $g(x)=1-f(x)$ with target alphabet $\{1,\ldots,M_D+1\}$ using Lemma~\ref{lem:sep}(3).

To obtain the symmetric bound $\Bdim(E)\le\delta_D-\eta'$ without requiring $I_D\subset f(I)$, observe that the compact set $f(K_A)\cap K_D\subset f(I)$ can be covered by finitely many even-length cylinders $[v_1]_D,\ldots,[v_m]_D\subset f(I)$ of $K_D$. On each $[v_j]_D=P(v_j)K_D$, the composition $h_j=f^{-1}\circ P(v_j)$ is a diffeomorphism on an open neighborhood of $I_D$ that remains real-analytic (or projectively nondegenerate $C^3$) and outside $\PGL_2(\Q)$, because $P(v_j)\in\SL_2(\Z)$. Applying the first half of the proof to $(D,A,h_j)$ gives $\Bdim(K_D\cap h_j^{-1}(K_A))\le\delta_D-\eta_j$. Since $f^{-1}\circ P(v_j)$ is bi-Lipschitz on $K_D$ and upper box dimension is finitely stable, $\Bdim(E)=\max_{1\le j\le m}\Bdim(K_D\cap h_j^{-1}(K_A))\le\delta_D-\min_j\eta_j$. This proves \eqref{eq:drop}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:FM}]
Both $f(x)=x+\alpha$ ($\alpha\notin\Q$) and $f(x)=x^k$ ($k\ge2$) are real-analytic increasing diffeomorphisms on $(0,\infty)$ that do not lie in $\PGL_2(\Q)$. Apply Theorem~\ref{thm:drop} with $A=D=\{1,\ldots,M\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limsup}]
Assume without loss of generality $f'>0$ (reflecting via $1-f$ otherwise, which changes at most the first two digits and shifts denominators by a constant factor). For each $N\ge 4l/\delta$, put
\[
 F_N=\big\{x\in K_A:\ \|\pi_{N,l}(f(x))-\gamma_l\|_{\TV}\ge\delta\text{ and }q_{N+l+1}(f(x))\le e^{\Lambda N}\big\},\qquad
 r_N=\frac{1}{16 L_f e^{2\Lambda N}}.
\]
Let $\{x_1,\ldots,x_{M_N}\}$ be a maximal $r_N$-separated subset of $F_N$. For any $x'\in B(x_i,r_N/2)\cap K_A$, $|f(x')-f(x_i)|\le 1/(32 e^{2\Lambda N}) < 1/(8 q_{N+l+1}(f(x_i))^2)$. By Lemma~\ref{lem:sep}(1) at depth $N+l-1$, $f(x')$ shares the first $N+l-1$ partial quotients of $f(x_i)$, so $\pi_{N,l}(f(x'))$ and $\pi_{N,l}(f(x_i))$ agree on all $N$ sliding length-$l$ windows except at most the final one. For $N\ge 4/\delta$, this forces $\|\pi_{N,l}(f(x'))-\gamma_l\|_{\TV}\ge\delta/2$. By \eqref{eq:ahlfors} and \cite[Corollary~8]{NP} at tolerance $\delta/2$,
\[
 M_N\, c_A (r_N/2)^{\delta_A}\le C e^{-c N}\implies M_N\le C_1 r_N^{-(\delta_A-\eta)},\qquad \eta=\frac{c}{2\Lambda}>0.
\]
For every $s>\delta_A-\eta$, the tail cover $\{B(x_i,r_N):N\ge N_0,\ 1\le i\le M_N\}$ of $E(l,\delta,\Lambda)$ satisfies
\[
 \sum_{N\ge N_0} M_N (2r_N)^s \le C_2\sum_{N\ge N_0} r_N^{s-(\delta_A-\eta)} \longrightarrow 0\qquad(N_0\to\infty),
\]
proving $\Hdim E(l,\delta,\Lambda)\le \delta_A-\eta$. For a forbidden word $w$ of length $l$, take $\delta=\gamma_l(\{w\})>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:discrete}]
Because $g$ is a $C^2$ diffeomorphism, its osculating projective jet $H_g:[0,1]\to\SL_2(\R)$ (which depends only on $g,g',g''$) is continuous on $[0,1]$. On every bounded complementary interval $J$ of $K_0$, $g|_J$ agrees with $Q_J\in\PGL_2(\R)$, so $f=g^{-1}$ agrees identically with $Q_J^{-1}$ on the nonempty open interval $g(J)$. If $Q_J^{-1}\notin\PGL_2(\Z)$, then either $Q_J^{-1}\notin\PGL_2(\Q)$ (contradicting \cite[Theorem~1]{NP} on $g(J)$, since $Q_J^{-1}$ is $C^\infty$) or $Q_J^{-1}\in\PGL_2(\Q)\setminus\PGL_2(\Z)$ (contradicting \cite[Theorem~2]{NP} for $\mathcal N_r$ and \cite[Theorem~1]{RR} for $D(x)$, both of which produce counterexamples on a Hausdorff-dimension-one set inside $g(J)$). Consequently $Q_J\in\PGL_2(\Z)$ for every complementary interval $J$. Thus the continuous projective map $[H_g]:[0,1]\to\PGL_2(\R)$ takes values in the discrete subgroup $\PGL_2(\Z)$ throughout the dense open set $(0,1)\setminus K_0$. By continuity, $[H_g]$ is globally constant with value in $\PGL_2(\Z)$, so $g$ and $f=g^{-1}$ lie globally in $\PGL_2(\Z)$.
\end{proof}

\begin{rem}
Theorem~\ref{thm:discrete} rules out the gap-rationalization mechanism of \cite[Theorem~3]{NP} for $\mathcal N_r$ ($r<\infty$) and $D(x)$, leaving open whether \emph{any} nonlinear $C^{2,1}$ (or $C^1$) diffeomorphism can preserve $\mathcal N_r$ or $D(x)$.
\end{rem}


\begin{thebibliography}{9}
\bibitem{AR} T. Peronvuo. \emph{Smooth embeddings and the digit alphabet of a continued-fraction Cantor set}. Preprint, January 2027. \href{https://github.com/tuomasvp/alphabet-rigidity}{github.com/tuomasvp/alphabet-rigidity}.
\bibitem{NP} T. Peronvuo. \emph{Which smooth maps preserve continued-fraction normality?} Preprint, January 2027. \href{https://github.com/tuomasvp/normality-preservers}{github.com/tuomasvp/normality-preservers}.
\bibitem{RR} T. Peronvuo. \emph{Rational rigidity and full-dimensional distortion of finite-state dimension for continued fractions}. Preprint, January 2027. \href{https://github.com/tuomasvp/rational-rigidity}{github.com/tuomasvp/rational-rigidity}.
\end{thebibliography}
\end{document}